\documentclass[11pt]{article}
\usepackage{iftex}
\ifPDFTeX\usepackage[T1]{fontenc}\fi
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage{microtype,enumitem}
\usepackage[letterpaper,margin=1.15in]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Twofold circuit covers of binary matroids without a Fano minor},
  pdfauthor={Ben Lund}
}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\F}{\mathbb F_2}
\newcommand{\spn}[1]{\langle #1\rangle}
\newcommand{\CC}{\mathcal C}
\newcommand{\sD}{\mathbin{\triangle}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\step}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\title{Twofold circuit covers of binary matroids\\without a Fano minor}
\author{Ben Lund\thanks{Institute of Mathematics and Interdisciplinary Sciences,
  Xidian University, Xi'an, China.
  \newline Email:~\href{mailto:lund.ben@gmail.com}{\texttt{lund.ben@gmail.com}}.}}
\date{December 26, 2026}

\begin{document}

\maketitle

\begin{abstract}
We prove McGuinness's conjecture that every simple connected binary
matroid $M$ with at least two elements and no Fano minor admits a
collection of at most $r(M)$ circuits in which every element of $M$
occurs at least twice.
\end{abstract}



\section{Introduction}

All matroids are finite. An \emph{$h$-fold circuit cover} of $M$ is a
multiset of circuits covering each element at least $h$ times. Write
$\theta_h(M)$ for its minimum possible size, counting repetitions.
We prove a conjecture of McGuinness, stated in
\cite[Conjecture~5.1]{EG} and \cite[Conjecture~1.4]{graph}.

\begin{theorem}\label{main}
Let $M$ be a simple connected binary matroid with at least two elements
and no $F_7$-minor. Then $\theta_2(M)\le r(M)$.
\end{theorem}

The size condition excludes the singleton coloop. Applying the theorem
to each component and adding ranks gives the same bound for all simple
coloopless binary matroids with no $F_7$-minor, in particular for all
simple coloopless regular matroids.

As an immediate consequence, we obtain the following weighted version.

\begin{corollary}\label{weighted}
Let $M$ be as in Theorem~\ref{main}, with circuit set $\CC(M)$. For
every $w\colon E(M)\to\mathbb R_{\ge0}$,
\[
 w(E(M))\le \frac{r(M)}2\max_{C\in\CC(M)}w(C),
 \qquad w(S)=\sum_{e\in S}w(e).
\]
The fractional circuit covering number of $M$ is at most $r(M)/2$.
\end{corollary}
\begin{proof}
For a cover $\mathcal D$ given by Theorem~\ref{main},
$2w(E(M))\le\sum_{C\in\mathcal D}w(C)\le r(M)\max_C w(C)$.
Giving each occurrence weight $1/2$ yields a fractional cover.
\end{proof}

The bounds in Theorem~\ref{main} and Corollary~\ref{weighted} are all
sharp for the cycle matroid of $K_{r+1}$, $r\ge2$,
with unit weights. Its rank is $r$, its size is $r(r+1)/2$ and its
largest circuit has size $r+1$.

\subsection*{Origins of the conjecture}

Write $c(M)$ and $c^*(M)$ for the size of a largest circuit and a
largest cocircuit of $M$, respectively. Lemos and Oxley~\cite{LOsize}
proved that every connected matroid with at least two elements satisfies
\[
 2|E(M)|\le c(M)c^*(M).
\]
Oxley~\cite[Question~3.12]{survey} asked, in dual form, whether
$\theta_2(M)\le c^*(M)$ for every such matroid. His question grew out
of a theorem of Neumann-Lara, Rivera-Campo and Urrutia~\cite{bonds}.
They showed that in a $2$-connected loopless graph of circumference
$c$, one can choose $c$ bonds covering each edge at least twice.
This gives the cographic case of Oxley's question.

McGuinness proved the graphic~\cite{through} and regular~\cite[Theorem~2.4]{frac}
cases of Oxley's conjecture. He also proved that the fractional circuit
covering number of every connected matroid $M$ with at least two elements
is at most $c^*(M)/2$~\cite[Theorem~3.2]{frac}.

The link between the two problems is a count of incidences. For any
twofold circuit cover $\mathcal D$,
\[
 2|E(M)|\le \sum_{C\in\mathcal D}|C|\le |\mathcal D|\,c(M).
\]
Thus an affirmative answer to Oxley's question would imply the
Lemos--Oxley inequality.

In the class of matroids considered in Theorem~\ref{main},
McGuinness~\cite[Theorem~1.5]{EG} proved the bound
\[
 2|E(M)|\le r(M)c(M).
\]
For graphic matroids this recovers the circumference bound of
Erd\H{o}s and Gallai~\cite{erdos}. Since $c(M)\le r(M)+1$, it also
gives Murty's bound $|E(M)|\le\binom{r(M)+1}{2}$ for simple binary
matroids with no $F_7$-minor~\cite{murty}. As McGuinness observed
in \cite[\S5]{EG}, the same incidence count suggests replacing
$c^*(M)$ by $r(M)$ in Oxley's covering question. This is precisely
Theorem~\ref{main}.

The rank and the size of a largest cocircuit are incomparable.
For $M=M(C_n)$ we have $r(M)=n-1$ and $c^*(M)=2$, whereas for
$M=M(K_n)$ we have $r(M)=n-1$ and $c^*(M)=\lfloor n^2/4\rfloor$.

\subsection*{Graph covers and exact multiplicity}

For a simple $2$-connected graph on $n$ vertices, Fan~\cite{fan}
proved that $\lfloor(2n-1)/3\rfloor$ cycles suffice to cover every
edge at least once. McGuinness~\cite[Theorem~1.5]{graph} showed that
for every simple bridgeless graph on $n$ vertices, $n-1$ cycles
suffice to cover each edge at least twice. His dual result~\cite[Theorem~3.2]{graph}
gives at most $m-n+1$ bonds covering each edge at least twice in a
$3$-edge-connected loopless graph with $m$ edges and $n$ vertices.
These are the graphic and cographic cases of Theorem~\ref{main},
both of which we use in the proof.

Bondy's small cycle double cover conjecture~\cite{bondy} asks for
a collection of at most $n-1$ cycles that cover each edge of a simple
$2$-edge-connected graph on $n$ vertices \emph{exactly} twice.
This conjecture remains open and strengthens the cycle double cover
theorem proved by OpenAI~\cite{cdc,oum}, which imposes
no restriction on the number of cycles. The cycle double cover theorem,
together with a result of Jamshy and Tarsi~\cite[\S2]{JT}, implies
that every coloopless regular matroid admits a collection of circuits
covering each element exactly twice~\cite[\S9.5, Theorem~27]{oum}.
It is natural to ask whether every simple coloopless regular matroid
$M$ admits such a collection of at most $r(M)$ circuits. The corresponding
statement for the entire class of matroids considered in Theorem~\ref{main}
is false. Indeed, every circuit of $F_7^*$ has size four, and $4\nmid 14$.

\subsection*{Proof overview}

We argue by induction using Seymour's decomposition theorem~\cite{seymour}.
In Section~\ref{sep} we construct the two smaller matroids associated
with a separation and handle the case of a $2$-separation. The main
difficulty arises at a $3$-separation, where we must combine circuit
covers across a common triangle, saving two circuits while preserving
double coverage of any elements of the triangle present in the original
matroid. In Section~\ref{splitsec} we use a theorem of Lehman in a binary
quotient to obtain a splitting lemma that allows us to modify how
circuits meet the common triangle. In Section~\ref{glue} we use this
flexibility to combine the two covers while saving two circuits.
Section~\ref{integral} completes the induction
using the graphic and cographic results of McGuinness and treating the
two exceptional matroids $F_7^*$ and $R_{10}$ directly.

\section{The two sides of a separation}\label{sep}

Jamshy and Tarsi~\cite[\S2]{JT} and Lai and Poon~\cite[(3.7)--(3.8)]{LP}
work in the dual setting and match cycles according to the pairs they
use in a common triad. A binary cycle may consist of several disjoint
circuits. To control the number of circuits, we work with a common
triangle and arrange that each match produces a single circuit.

Identify a simple binary matroid $M$ with a set of distinct nonzero
vectors over $\F$. Write $\spn S$ for the span of $S$ and put
$\lambda_M(S)=r(S)+r(E(M)\setminus S)-r(M)$. We use the following
two settings.
\begin{itemize}
\item $M$ is connected and $(X,Y)$ is an exact $2$-separation with
$|X|,|Y|\ge2$. Put $d=1$.
\item $M$ is $3$-connected and $(X,Y)$ is an exact $3$-separation with
$|X|,|Y|\ge4$. Put $d=2$.
\end{itemize}
In either case define
\[
 W=\spn X\cap\spn Y,\quad T=W\setminus\{0\},\quad R=T\cap E(M),
 \qquad A=X\setminus T,\quad B=Y\setminus T.
\]
Then $\dim W=\lambda_M(X)=d$ and $E(M)=A\sqcup B\sqcup R$.
Call the points of $R$ \emph{real}. The completed sides $M_A,M_B$ are
the vector matroids on $A\cup T,B\cup T$, respectively, each with
one copy of every point of $T$.

\begin{lemma}\label{sides}
The completed sides are simple connected matroids, each isomorphic to
a proper minor of $M$ with at least two elements. Moreover,
\[
 \spn A\cap\spn B=W,\qquad r(M_A)+r(M_B)=r(M)+d.
\]
For every $H\subseteq A$ we have $\lambda_{M_A}(H)=\lambda_M(H)$,
and similarly on side $B$.
\end{lemma}
\begin{proof}
The size conditions give $A,B\ne\varnothing$ and ensure that both
completed sides are smaller than $M$. The rank identity follows from
$\spn{A\cup T}=\spn X$ and $\spn{B\cup T}=\spn Y$.

Since $E(M)\setminus A$ spans $\spn Y$, we have
$\lambda_M(A)=\dim(\spn A\cap W)$. If $A$ were a singleton, its
element would lie outside $W$ and be a coloop. Thus $|A|\ge2$ and
connectivity gives $\lambda_M(A)\ge d$. It follows that $W\subseteq
\spn A$, and likewise $W\subseteq\spn B$. For $H\subseteq A$,
\[
 \spn H\cap\spn{E(M)\setminus H}
 =\spn H\cap\big(\spn{A\setminus H}+W\big).
\]
Indeed, the contribution from $\spn Y$ to a vector on the left must
lie in $\spn X$, and hence in $W$. The reverse inclusion follows from
$W\subseteq\spn Y$. Taking dimensions proves the assertion about
$\lambda$. As $T$ is a point or a triangle, any disconnection of $M_A$
would give a component $H\subseteq A$ with $\lambda_M(H)=0$,
a contradiction. The same argument applies to $M_B$.

For $d=1$, write $T=\{p\}$ and choose a minimal subset of $B$ spanning
$p$. Contract all but one of its elements. Delete $R$ and all elements
of $B$ outside the chosen subset. By minimality the contracted span
misses $p$ and so meets
$\spn X$ trivially. The surviving element represents $p$ in the
quotient, giving $M_A$. Interchange $A$ and $B$ for $M_B$.

For $d=2$, adjoin the three vectors of $T$ to $M$ with fresh labels
$T'$, obtaining $N$. Since $|X|,|Y|\ge4$, the restrictions
$N|(X\cup T')$ and $N|(Y\cup T')$ have binary $3$-sum $M$
\cite[Proposition~9.3.4]{oxley}. By $3$-connectivity each is isomorphic
to a minor of $M$~\cite[Proposition~9.3.5]{oxley}. Delete the original
copies of the points of $R$ from these summands. Each is parallel to
its new representative, and we obtain $M_A$ and $M_B$ up to relabelling.
\end{proof}

\begin{lemma}\label{two}
If $d=1$, then $\theta_2(M)\le\theta_2(M_A)+\theta_2(M_B)-1$.
\end{lemma}
\begin{proof}
Write $T=\{p\}$. Choose minimum twofold covers of the two sides.
Take one circuit through $p$ from each and replace them by their union minus $p$.
The two remainders are independent, each sums to $p$, and their spans
meet in $\spn p$. Hence their union is a circuit. If $p$ is real,
at least two occurrences of $p$ remain. Otherwise complete each
remaining circuit through $p$ in the same way, using a fresh copy
of the chosen opposite remainder at no additional cost.
\end{proof}

\section{Splitting paths at the common triangle}\label{splitsec}

Assume $d=2$ and write $T=\{i,j,k\}$ in any order, so that $i+j=k$.
An \emph{$i$-path} is an independent set $P\subseteq A$ or $P\subseteq B$
whose sum is $i$. It is \emph{pure} if $\spn P\cap W=\spn i$.
By Lemma~\ref{sides}, each side has an $i$-path, obtained by taking
a minimal set spanning $i$.

Every $i$-path $P$ gives a circuit $C=P\cup\{i\}$ on its side.
The path is pure precisely when $C\sD T=P\cup\{j,k\}$ is also a circuit.
Indeed, if $P$ is pure, the only nonzero sum in $W$ of a subset of
$P$ is $i$, attained only by $P$ itself. Otherwise $P$ spans $j$,
so $P\cup\{j\}$ is already dependent. This is the criterion used by
Fomin et al.~\cite[Lemmas~3.1--3.3]{FGLS}.

We use a quotient to split a path into paths
of the other two types. A related argument for bonds through a
prescribed edge appears in McGuinness~\cite[Lemma~3.1]{graph}.

\begin{lemma}[Splitting]\label{split}
Every $i$-path $P$ is the symmetric difference of a pure $j$-path
and a pure $k$-path on the same side.
\end{lemma}
\begin{proof}
Suppose $P\subseteq A$. Project $A\cup\{j\}$ modulo $\spn i$, keeping
distinct labels for parallel images. This gives $L=(M_A/i)\setminus k$.
For every nonempty $H\subseteq A$, Lemma~\ref{sides} gives
\[
 \lambda_L(H)=\lambda_M(H)-\mathbf 1_{\{i\in\spn H\}}\ge1.
\]
Indeed, contracting $i$ lowers the rank of $H$ precisely when $i\in\spn H$.
Since $j,k$ span $i$, it lowers the ranks of the whole matroid and of
the complement of $H$ by one. Deleting $k$, now parallel to $j$, changes
neither rank. For a singleton $H$ the indicator vanishes, and for
$|H|\ge2$ we have $\lambda_M(H)\ge2$ by $3$-connectivity.
Every nontrivial partition has a side avoiding $j$, so $L$ is connected.

The set $P$ is a circuit of $L$. Its sum before projection is $i$,
and independence rules out a nonempty proper subset summing to $0$
or to $i$, in the latter case by taking the complement in $P$.
By Lehman's theorem~\cite{lehman}, as stated by Cornu\'ejols and
Guenin~\cite[Theorem~2.7]{CG}, there are circuits $D_1,D_2$ of $L$ through
$j$ with $P=D_1\sD D_2$. Put $J=D_1\setminus\{j\}$ and
$K=D_2\setminus\{j\}$. Both sets are independent modulo $\spn i$.
Their sums before projection belong to $\{j,k\}$ and differ by the
sum of $J\sD K=P$, namely $i$. Thus, in some order, they are a
$j$-path and a $k$-path. Neither span contains $i$, proving purity.
\end{proof}

In particular, pure paths of all three types exist on both sides.
We will use two rules for paths on opposite sides.
\begin{enumerate}[label=(\roman*)]
\item Two $i$-paths, at least one pure, have circuit union. Their spans
meet in $\spn i$, so the unique nonzero dependence uses the entire union.
\item A pure $i$-path and a pure $j$-path together with $k$ form a
circuit if $k\in R$. Their spans meet trivially, so their union is
independent and sums to $k$.
\end{enumerate}

\section{Combining covers across the triangle}\label{glue}

\begin{lemma}\label{three}
If $d=2$, then for every integer $h\ge1$,
\[
 \theta_h(M)\le\theta_h(M_A)+\theta_h(M_B)-h.
\]
\end{lemma}
\begin{proof}
Fix minimum $h$-fold covers of the two sides. Keep the circuits disjoint
from $T$. For each remaining occurrence $C$ record its \emph{trace}
$C\cap T$ and its \emph{outside part} $C\setminus T$. The possibilities are
\[
\begin{array}{c|c|l}
 \text{type}&\text{trace}&\text{outside part}\\ \hline
 S_i & \{i\} & \text{an }i\text{-path}\\
 D_i & \{j,k\} & \text{a pure }i\text{-path}\\
 T & T & \varnothing .
\end{array}
\]
Indeed, the outside part of a circuit meeting $T$ in $\{j,k\}$ is
an $i$-path, pure by the criterion in Section~\ref{splitsec}.
We refer to the occurrences themselves by their types, so two
occurrences of $D_i$ may have different outside parts.

\step{Operations}
Each unused occurrence can be completed individually with at most one
circuit of $M$ covering its outside part and all real points in its
trace. For $S_i$, add $i$ if real, and otherwise add a pure $i$-path
from the other side. For $D_i$, add both $j,k$ if real. If only $j$
of the two is real, add $j$ and an opposite pure $k$-path by (ii).
If neither is real, add an opposite pure $i$-path by (i). For a full
trace $T$, use $T$ itself if $R=T$, a pure $i$-path with $j,k$ if
$R=\{j,k\}$, or an $i$-path with $i$ if $R=\{i\}$. If $R$ is empty
discard the full trace.

Individual completion gives one circuit per occurrence at most.
To save circuits we use the following operations.
\begin{itemize}
\item \emph{Match} $D_i$ to an opposite $S_i$ or $D_i$ by (i).
This saves one circuit and covers no point of $R$.
\item \emph{Join} $D_i$ to an opposite $D_j$ through $k\in R$ by (ii).
This saves one circuit and covers $k$.
\item \emph{Split} $S_i$ into $D_j,D_k$ on its own side by
Lemma~\ref{split}, at a cost of one circuit.
\item \emph{Discard} a full trace, saving one circuit.
\end{itemize}
The match of complementary traces $D_i,S_i$ is the circuit rule
of Hochst\"attler and Jackson~\cite{HJ}, stated in
\cite[Lemma~4.1]{WWZ}. Wei, Wu and Zhang use it after deleting
parallel copies of triangle points to obtain distinct circuit lengths
\cite[proofs of Theorems~4.4 and~4.5]{WWZ}.

Each match or join consumes one occurrence from each side. Auxiliary
paths in individual completions are fresh copies. By Lemma~\ref{split},
each element of the original outside part belongs to exactly one of
the two paths after a split, though they may overlap elsewhere.
No operation combines two outside parts from the same side into one
circuit. Thus distinct input occurrences covering a given outside
element yield distinct output occurrences covering it. It remains
to count circuits and check coverage on $R$.

\step{The three pair traces}
Write $\Delta=\{D_i,D_j,D_k\}$. Suppose one side supplies $\Delta$
and the other supplies a cover of $T$ containing no full trace.
We can save two circuits while retaining at least the entire
multiplicity of each real point in the latter cover. Complete all
unused occurrences individually. It suffices to treat an
inclusion-minimal cover, which up to relabelling is one of
\[
 X_{ij}=\{D_i,D_j\},\qquad Y_i=\{D_i,S_i\},\qquad
 Z=\{S_i,S_j,S_k\}.
\]
Indeed, two distinct pairs suffice, a single pair needs its missing
point, and without pairs all three singletons are needed.

\begin{itemize}
\item For $X_{ij}$ use the two corresponding pairs in $\Delta$.
If $k$ is real, join them crosswise through $k$ twice. Otherwise
match equal types. The unused $D_k$ of $\Delta$ covers the real
points among $i,j$.
\item For $Z$ match $S_i,S_j$ to $D_i,D_j$ of $\Delta$. The
remaining $D_k,S_k$ cover $R$ after individual completion.
\item For $Y_i$, suppose one of $j,k$ is real, say $k$. Match $S_i$
to $D_i$ of $\Delta$ and join the opposite $D_i$ to $D_j$ of
$\Delta$ through $k$. The remaining $D_k$ accounts for $i,j$.

If $R\subseteq\{i\}$, split $S_i$ in $Y_i$, giving $\Delta$ on
both sides. Match the two $D_i$'s. If $i$ is real, join $D_j,D_k$
crosswise through $i$ twice. Otherwise match equal types. Three
savings pay for the split and leave a net saving of two.
\end{itemize}

\step{Combining ordinary covers}
One cover of $T$ on each side suffices to save one circuit and
cover $R$ once. If there is a full trace, discard it and complete
the opposite cover individually. Otherwise reduce both covers to
minimal ones. At cost one, $X_{ij}$ can be enlarged to $\Delta$
by adding a $D_k$ made from any pure $k$-path on that side.
Likewise, $Y_i$ becomes $\Delta$ by splitting $S_i$. In either
case the preceding argument saves two and preserves the opposite
cover on $R$. For $Z$ against $Z$, split $S_i$ on one side and
match the resulting $D_j,D_k$ to the opposite $S_j,S_k$. The
remaining three singletons cover $R$ after individual completion.

\step{Combining twofold covers}
A copy of $\Delta$ on one side and any twofold cover of $T$ on the
other suffice to save two circuits and cover $R$ twice. If the other
cover has two full traces, discard them and complete $\Delta$
individually. Otherwise its nonfull traces cover $T$ at least once,
so the argument for $\Delta$ preserves all their real incidences.
Complete any remaining full trace individually.

\step{Finishing the proof}
On each side partition the traces, apart from extras, into ordinary
covers worth one unit and copies of $\Delta$ worth two units,
totalling $h$. Set aside full traces as long as they are available
and the demand is positive, lowering it by one each time. Then remove
copies of $\Delta$ while possible and the demand is at least two,
lowering it by two each time. At demand one take an ordinary cover.
If demand $m\ge2$ remains, some $D_k$ is absent. Put $m$ occurrences
through $k$ in separate groups. Fill the gaps at $i$ and $j$
independently. For each point there are at least as many unused
occurrences containing it as groups missing it, and no occurrence
contains both.

Pair opposite copies of $\Delta$ first. Pair each surplus $\Delta$
with two opposite ordinary covers, then pair the remaining ordinary
covers one for one. The totals agree, so this uses all $h$ units on
each side. We save one circuit per unit and cover every real point
at least $h$ times. Complete any extras individually.
\end{proof}

\section{Completing the induction}\label{integral}

\begin{proof}[Proof of Theorem~\ref{main}]
We induct on $|E(M)|$. The smallest possible matroid is a triangle,
which we use twice. In either setting of Section~\ref{sep}, the
completed sides satisfy the hypotheses by Lemma~\ref{sides}.
By Lemma~\ref{two} for $d=1$ and Lemma~\ref{three} with $h=2$ for
$d=2$,
\[
 \theta_2(M)\le\theta_2(M_A)+\theta_2(M_B)-d
 \le r(M_A)+r(M_B)-d=r(M).
\]
We may therefore assume that $M$ is $3$-connected and has no exact
$3$-separation with at least four elements on each side.

Applying \cite[Proposition~12.2.3]{oxley} to $M^*$ shows that $M$
is regular or isomorphic to $F_7^*$. In the regular case Seymour's
decomposition theorem~\cite{seymour}, in the form of
\cite[Corollary~13.4.6]{oxley}, leaves the graphic and cographic
cases and $R_{10}$. Indeed, a $3$-sum would give an excluded
$3$-separation by \cite[Proposition~9.3.4]{oxley}.

If $M$ is graphic, represent it by a connected graph. The graph is
simple and bridgeless, so McGuinness's theorem~\cite[Theorem~1.5]{graph}
gives a twofold cover by at most $|V|-1=r(M)$ circuits.
If $M$ is cographic, represent $M^*$ by a connected graph. It is
loopless and has no bond of size one or two. Its bonds are the
circuits of $M$, so \cite[Theorem~3.2]{graph} gives the bound
$|E|-|V|+1=r(M)$.

For $F_7^*$ fix a point of the Fano plane and use the complements
of the four lines avoiding it. These circuits cover the fixed point
four times and every other point twice, and $r(F_7^*)=4$.

Finally, represent $R_{10}$ by the five unit columns $e_i$ and the
columns $f_i=e_{i-1}+e_i+e_{i+1}$, with indices modulo five
\cite[\S12.2]{oxley}. The five sets
\[
 \{f_i,f_{i+1},e_{i-1},e_{i+2}\},\qquad i\in\mathbb Z/5\mathbb Z,
\]
are circuits, since each consists of four distinct nonzero columns
summing to zero. Every column occurs twice and $r(R_{10})=5$.
\end{proof}

\subsection*{Use of artificial intelligence}

All proofs and most of the writing in this paper are due to
ChatGPT Astra~6.3.

\end{document}